\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Clique numbers of zero-divisor graphs of matrices over finite principal ideal rings},
  pdfauthor={Responsible person: Yufeng Liu}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}

\title{Clique numbers of zero-divisor graphs of\\ matrices over finite principal ideal rings}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{1 January 2027}

\begin{document}
\maketitle

\begin{abstract}
We study the clique number of the zero-divisor graph of the matrix ring $M_n(R)$, where $R$ is a finite commutative principal ideal ring and $n\in\{2,3,4\}$. It is determined for $n=2$ and every such $R$, and for $n=3,4$ when at most one local factor of $R$ has odd nilpotency index; in particular for all finite chain rings. For example, $\omega(\Gamma(M_2(\Z/m\Z)))=m^2/s+2\nu(s)-1$, where $s$ is the product of the primes dividing $m$ to an odd power and $\nu(s)$ is their number. For chain rings with $n=3,4$ a clique containing a matrix with a unit entry is reduced to matrices of size one less and the other cliques are treated by induction on the nilpotency index; products are handled by a weighted clique bound which is multiplicative. The theorems are formally verified in Lean~4.
\end{abstract}

\section{Introduction}
For a ring $A$ let $\Gamma(A)$ be the graph whose vertices are the nonzero zero divisors of $A$, two distinct vertices $x,y$ being adjacent if $xy=0$ or $yx=0$; let $\omega$ denote the clique number. Clique numbers of zero-divisor graphs have been studied since Beck~\cite{beck}; for matrix rings and other noncommutative rings see Akbari and Mohammadian~\cite{am}. Throughout, $R$ is a finite commutative chain ring with maximal ideal $(\pi)$, residue field of order $q$, and $\pi^t=0\ne\pi^{t-1}$ with $t\ge1$, so that $|R|=q^t$.

\begin{theorem}\label{main}
\[\omega(\Gamma(M_3(R)))=\begin{cases} q^{9t/2}-1 & (t \text{ even}),\\ (2q^2-q)\,q^{9(t-1)/2}+2 & (t\text{ odd}).\end{cases}\]
\end{theorem}

\begin{theorem}\label{four}
\[\omega(\Gamma(M_4(R)))=\begin{cases} q^{8t}-1 & (t \text{ even}),\\ (q^4+2q^3-2q^2)\,q^{8(t-1)}+3 & (t\text{ odd}).\end{cases}\]
\end{theorem}

Every finite commutative principal ideal ring is a finite product of finite chain rings, and for such products we have the following.

\begin{theorem}\label{pir}
Let $R\cong R_1\times\dots\times R_k$, where $R_i$ is a finite commutative chain ring with residue field of order $q_i$ and nilpotency index $t_i$. Let $n\in\{2,3,4\}$, let $h=\#\{i:t_i\text{ odd}\}$, and assume that $n=2$ or $h\le1$. Then
\[\omega(\Gamma(M_n(R)))=\prod_{i=1}^k\mu_i+nh-1,\]
where $\mu_i=q_i^{n^2t_i/2}$ for even $t_i$ and $\mu_i=\sigma_n(q_i)\,q_i^{n^2(t_i-1)/2}$ for odd $t_i$, with $\sigma_2(q)=q$, $\sigma_3(q)=2q^2-q$ and $\sigma_4(q)=q^4+2q^3-2q^2$.
\end{theorem}

\begin{corollary}\label{zm}
Let $m\ge2$, let $s$ be the product of the primes which divide $m$ to an odd power, and let $\nu(s)$ be their number. Then
\[\omega(\Gamma(M_2(\Z/m\Z)))=\frac{m^2}{s}+2\nu(s)-1.\]
\end{corollary}

For instance $\omega(\Gamma(M_2(\Z/6\Z)))=9$ and $\omega(\Gamma(M_2(\Z/12\Z)))=49$. The shape of these formulas is that of Beck's formula for the clique number of the zero-divisor graph of $\Z/m\Z$~\cite{beck}.

For $t=1$, that is $R=\mathbb F_q$, Theorems~\ref{main} and~\ref{four} are results of~\cite{m3}: $\omega(\Gamma(M_3(\mathbb F_q)))=2q^2-q+2$ and $\omega(\Gamma(M_4(\mathbb F_q)))=q^4+2q^3-2q^2+3$. For larger $t$ the proof of Theorem~\ref{four} uses a sharp bound for cliques of square-zero matrices over $\mathbb F_q$, Lemma~\ref{sq}. The corresponding values for $M_2(R)$, namely $q^{2t}-1$ and $q^{2t-1}+1$, were obtained in~\cite{m2}. The results for $M_2(R)$ and for fields are used in the proofs. Related questions for the compressed zero-divisor graphs of matrix rings over fields were raised in~\cite{djs}.

\section{Large cliques in \texorpdfstring{$M_3(R)$}{M3(R)}}
Let $t=2k$. The nonzero matrices with all entries in $\pi^kR$ have pairwise product $0$, and there are $q^{9k}-1$ of them.

Let $t=2k+1$. For $L\subseteq\{1,2,3\}^2$ let $S_L$ be the set of matrices whose entries at the positions in $L$ lie in $\pi^kR$ and whose other entries lie in $\pi^{k+1}R$. Put $L_1=\{(1,2),(1,3)\}$ and $L_2=\{(1,3),(2,3)\}$. A product $xy$ with $x\in S_{L_a}$, $y\in S_{L_b}$ vanishes if there are no $i,m,j$ with $(i,m)\in L_a$ and $(m,j)\in L_b$, and this holds for $(a,b)=(1,1),(2,2),(2,1)$. Hence any two members of $S_{L_1}\cup S_{L_2}$ annihilate on one side. Let $E_i=\pi^ke_{ii}$. Then $E_iE_j=0$ for $i\ne j$, and for each $a$ and $i$ either row $i$ or column $i$ of the pattern $L_a$ is empty, so $E_i x=0$ or $xE_i=0$ for every $x\in S_{L_a}$. Since $E_i\notin S_{L_1}\cup S_{L_2}$ and
\[|S_{L_1}\cup S_{L_2}|=2q^{9k+2}-q^{9k+1}=(2q^2-q)q^{9k},\]
the set $S_{L_1}\cup S_{L_2}\cup\{E_1,E_2,E_3\}$ without $0$ is a clique with $(2q^2-q)q^{9k}+2$ vertices.

\section{The upper bound for \texorpdfstring{$M_3(R)$}{M3(R)}}
Call a set $D\subseteq M_3(R)$ \emph{admissible} if $0\in D$ and $xy=0$ or $yx=0$ for all distinct $x,y\in D$. For an integer $W\ge1$ let
\[\mathrm{wt}_W(D)=W\cdot\#\{x\in D: x^2=0\}+\#\{x\in D:x^2\ne0\},\]
and let $b_W(t)$ be $Wq^{9t/2}$ for even $t$ and $W(2q^2-q)q^{9(t-1)/2}+3$ for odd $t$. We show $\mathrm{wt}_W(D)\le b_W(t)$ by induction on $t$; the case $W=1$ gives $|D|\le b_1(t)$ and hence Theorem~\ref{main}.

\subsection*{The field case $t=1$}
By~\cite{m3}, $|D|\le 2q^2-q+3$, and $D$ has at most $2q^2-q$ square-zero members: a nonzero square-zero matrix is $uh^{\mathsf T}$ with $h^{\mathsf T}u=0$, and at most $2q+1$ point--line flags occur in $D$, each with $q-1$ multiples. With $B=2q^2-q$ and $s$ the number of square-zero members, $\mathrm{wt}_W(D)=(W-1)s+|D|\le (W-1)B+B+3$.

\subsection*{A member with a unit entry}
Let $t\ge2$ and suppose that some $x_0\in D$ has a unit entry, say in row $i$ and column $j$. Let $A=\{y\in D\setminus\{x_0\}: x_0y=0\}$ and $B=\{y\in D\setminus\{x_0\}:yx_0=0\}$, so $D\subseteq\{x_0\}\cup A\cup B$. The $i$-th row $v^{\mathsf T}$ of $x_0$ has a unit entry, hence there is $g\in\mathrm{GL}_3(R)$ with first row $v^{\mathsf T}$. Every $y\in A$ satisfies $v^{\mathsf T}y=0$, so $gyg^{-1}$ has first row $0$. Conjugation preserves products; replacing $A$ by $gAg^{-1}$ we may write its members as
\[y=\begin{pmatrix}0&0\\ c&N\end{pmatrix},\quad c\in R^2,\ N\in M_2(R),\qquad yy'=\begin{pmatrix}0&0\\ Nc'&NN'\end{pmatrix}.\]
Thus $yy'=0$ if and only if $Nc'=0$ and $NN'=0$. The matrices $N$ which occur, together with $0$, form a set in $M_2(R)$ whose distinct members annihilate on one side; by~\cite{m2} there are at most $s$ of them, where $s=q^{2t}$ for even $t$ and $s=q^{2t-1}+2$ for odd $t$. For $N=0$ there are at most $q^{2t}$ members of $A$ with this $N$. Let $N\ne0$. The members with $Nc=0$ number at most $|\ker N|\le q^{2t-1}$, because a nonzero row $(\alpha,\beta)$ of $N$ gives $\#\{c:\alpha c_1+\beta c_2=0\}\le q^t\cdot q^{t-1}$. There is at most one member with $Nc\ne0$: two of them, $y\ne y'$, would satisfy $yy'\ne0\ne y'y$. Hence
\[|A|\le q^{2t}+s\,(q^{2t-1}+1).\]
The same bound holds for $B$ by transposition. Therefore $|D|\le 1+2q^{2t}+2s(q^{2t-1}+1)$.

For even $t=2m$ the right side is $1+4q^{4m}+2q^{8m-1}\le q^{9m}$. For odd $t=2m+1\ge3$ it is $2q^{8m+2}+2q^{4m+2}+6q^{4m+1}+5$; here $2q^{4m+2}+6q^{4m+1}+5\le q^{8m+2}$, so the right side is at most $3q^{8m+2}\le(2q^2-q)q^{9m}$, as $2q^2-q\ge 3q$. In both cases $\mathrm{wt}_W(D)\le W|D|\le b_W(t)$.

\subsection*{All entries in $(\pi)$}
Suppose now that every member of $D$ has all entries in $(\pi)$. If $t=2$, all products in $D$ vanish and $|D|\le q^9$, so $\mathrm{wt}_W(D)\le Wq^9$. Let $t\ge3$ and $\bar R=R/(\pi^{t-2})$, a chain ring of nilpotency index $t-2$ with the same residue field. For $y\in D$ write $y=\pi y'$ and let $r(y)$ be the image of $y'$ in $M_3(\bar R)$; this is well defined, since $y'$ is determined modulo $\pi^{t-1}$. As $yz=\pi^2y'z'$, we have $yz=0$ if and only if $r(y)r(z)=0$. Hence $D'=r(D)$ is admissible. A fibre of $r$ has at most $q^9$ elements. Moreover, $r$ is injective on the members with $y^2\ne0$: if $r(y)=r(z)$ and $y\ne z$, then $yz=0$ or $zy=0$, so $r(y)^2=0$ and $y^2=0$. Consequently, by induction,
\[\mathrm{wt}_W(D)\le\mathrm{wt}_{q^9W}(D')\le b_{q^9W}(t-2)=b_W(t).\]
This completes the proof of Theorem~\ref{main}.\qed

\section{Square-zero matrices over a finite field}
Put $S=q^4+2q^3-2q^2$. Call $D\subseteq M_n(A)$ \emph{admissible} as before: $0\in D$, and distinct members annihilate on one side.

\begin{lemma}\label{sq}
An admissible set $D\subseteq M_4(\mathbb F_q)$ has at most $S$ members with $x^2=0$.
\end{lemma}
\begin{proof}
A nonzero $x$ with $x^2=0$ has $U=\operatorname{Im}x\subseteq K=\ker x$, $\dim U+\dim K=4$ and $\dim U\in\{1,2\}$. The number of $x$ with a given pair $(U,K)$ is at most $q-1$ if $\dim U=1$ and $(q^2-1)(q^2-q)$ if $\dim U=2$. Since $xy=0$ if and only if $\operatorname{Im}y\subseteq\ker x$, the set $T$ of pairs which occur is such that any two distinct $(U,K),(U',K')\in T$ satisfy $U\subseteq K'$ or $U'\subseteq K$. We show that the sum of these weights over $T$ is at most $S-1$.

Suppose first that no member of $T$ has $\dim U=2$. By \cite[the bound on cliques of subspace pairs]{m3}, $|T|\le 3q^2+2q+6$, and $(q-1)(3q^2+2q+6)\le S-1$.

Suppose that $(L,L)\in T$ with $\dim L=2$. It is the only member with $\dim U=2$: if $(M,M)$ is another, then $M\subseteq L$ or $L\subseteq M$. Every other member is a pair $(p,H)$ of a point and a hyperplane with $p\subseteq H$, and $p\subseteq L$ or $L\subseteq H$. There are at most $(q+1)^2$ members with $p\subseteq L\subseteq H$. Consider those with $p\subseteq L\not\subseteq H$; then $H\cap L=p$. For two of them, $p'\subseteq H$ gives $p'\subseteq H\cap L=p$, and similarly if $p\subseteq H'$; hence they all have the same point $p$, and there are at most $q^2$ hyperplanes through $p$ not containing $L$. Dually there are at most $q^2$ members with $p\not\subseteq L\subseteq H$. The total weight is at most
\[(q^2-1)(q^2-q)+(q-1)\bigl((q+1)^2+2q^2\bigr)=S-1.\qedhere\]
\end{proof}

\section{Large cliques in \texorpdfstring{$M_4(R)$}{M4(R)}}
For even $t=2k$ the nonzero matrices with all entries in $\pi^kR$ form a clique with $q^{16k}-1$ vertices. Let $t=2k+1$, let $F=R/(\pi)\cong\mathbb F_q$, and let $C\subseteq M_4(F)$ be a clique of $\Gamma(M_4(F))$ of the maximal size $S+3$~\cite{m3}, taken with the construction there, in which at most $4$ members have nonzero square. By Lemma~\ref{sq}, $C_0=\{a\in C\cup\{0\}:a^2=0\}$ then has exactly $S$ elements and $C_1=C\setminus C_0$ exactly $4$. For $a\in C_0$ take all matrices $x=\pi^ky$ with $y\equiv a\pmod\pi$; there are $q^{16k}$ of them, since $x$ is determined by $y$ modulo $\pi^{k+1}$. For $a\in C_1$ take one such $x$. Matrices obtained from distinct $a$ are distinct. If $x=\pi^ky$, $x'=\pi^ky'$ come from $a,a'$ with $aa'=0$, then $xx'=\pi^{2k}yy'=0$, because $yy'$ has all entries in $(\pi)$ and $\pi^{2k+1}=0$. Hence the chosen matrices form an admissible set with $Sq^{16k}+4$ elements, and removing $0$ gives a clique with $Sq^{16k}+3$ vertices.

\section{The upper bound for \texorpdfstring{$M_4(R)$}{M4(R)}}
For an admissible $D\subseteq M_4(R)$ and an integer $W\ge1$ we show $\mathrm{wt}_W(D)\le b'_W(t)$, where $b'_W(t)$ is $Wq^{8t}$ for even $t$ and $WSq^{8(t-1)}+4$ for odd $t$, by induction on $t$.

\emph{The case $t=1$.} By~\cite{m3}, $|D|\le S+4$, and by Lemma~\ref{sq} at most $S$ members are square-zero. As for $M_3$, $\mathrm{wt}_W(D)\le (W-1)S+S+4$.

\emph{A member with a unit entry.} Let $t\ge2$ and let $x_0\in D$ have a unit entry. Define $A$ and $B$ as for $M_3(R)$. After a conjugation the members of $A$ are $y=\left(\begin{smallmatrix}0&0\\ c&N\end{smallmatrix}\right)$ with $c\in R^3$, $N\in M_3(R)$, and $yy'=0$ if and only if $Nc'=0$ and $NN'=0$. The matrices $N$ which occur, together with $0$, form an admissible set in $M_3(R)$, so by Theorem~\ref{main} and its proof there are at most $s$ of them, where $s=q^{9t/2}$ for even $t$ and $s=(2q^2-q)q^{9(t-1)/2}+3$ for odd $t$. There are at most $q^{3t}$ members of $A$ with $N=0$, and for $N\ne0$ at most $|\ker N|+1$. If an entry $\alpha$ of $N$ is not divisible by $\pi^j$, then $\alpha$ has an annihilator of at most $q^{j-1}$ elements, so $|\ker N|\le q^{2t+j-1}$. Hence $|\ker N|\le q^{3t-2}$ unless all entries of $N$ lie in $(\pi^{t-1})$, when $|\ker N|\le q^{3t-1}$; there are at most $q^9$ such $N$. Therefore
\[|A|\le q^{3t}+s\,(q^{3t-2}+1)+q^9q^{3t-1}.\]
The same holds for $B$, and $|D|\le1+|A|+|B|$. For even $t\ge2$ this gives
\[|D|\le 1+2q^{3t}+2q^{15t/2-2}+2q^{9t/2}+2q^{3t+8}\le q^{8t}.\]
For odd $t=2m+1\ge3$ the bound is
\[2(2q^2-q)\,q^{15m+1}+\Bigl(1+2q^{6m+3}+6q^{6m+1}+2(2q^2-q)q^{9m}+6+2q^{6m+11}\Bigr).\]
The first term is at most $\frac12Sq^{16m}$ because $4(2q^2-q)\le S$. The bracket is at most $q^{16m+3}\le\frac12Sq^{16m}$ because $S\ge2q^3$. So $|D|\le Sq^{16m}$, and in both parities $\mathrm{wt}_W(D)\le W|D|\le b'_W(t)$.

\emph{All entries in $(\pi)$.} The argument for $M_3(R)$ applies with $9$ replaced by $16$: for $t=2$ we have $|D|\le q^{16}$, and for $t\ge3$ the map $r\colon D\to M_4(R/(\pi^{t-2}))$ has admissible image, fibres of at most $q^{16}$ elements, and is injective on the members with nonzero square, so $\mathrm{wt}_W(D)\le\mathrm{wt}_{q^{16}W}(r(D))\le b'_{q^{16}W}(t-2)=b'_W(t)$. This proves Theorem~\ref{four}.\qed

\section{Finite products}\label{prodsec}
We prove Theorem~\ref{pir}. Note that $M_n(R)\cong\prod_iM_n(R_i)$. For a finite ring $A$ call $C\subseteq A$ \emph{compatible} if $xy=0$ or $yx=0$ for all distinct $x,y\in C$, and write $\mathrm{wt}_W(C)$ as above. We say that $A$ has the \emph{bound} $(\mu,e)$ if $\mathrm{wt}_W(C)\le W\mu+e$ for every compatible $C\subseteq A$ and every integer $W\ge1$.

\begin{lemma}\label{prodlem}
If $A_1$ and $A_2$ have the bounds $(\mu_1,e_1)$ and $(\mu_2,e_2)$, where $\mu_1\ge1$, then $A_1\times A_2$ has the bound $(\mu_1\mu_2,e_1+e_2)$.
\end{lemma}
\begin{proof}
Let $C\subseteq A_1\times A_2$ be compatible and let $P_1,P_2$ be its two projections, which are compatible. Let $L_j=\{a\in P_j:a^2=0\}$ and $U_j=P_j\setminus L_j$. A member $(a,b)$ of $C$ has square zero if and only if $a\in L_1$ and $b\in L_2$, so there are at most $|L_1|\,|L_2|$ such members. If $(a,b),(a,b')\in C$ and $b\ne b'$, then $a^2=0$. Hence the members with $a\in U_1$ and $b\in L_2$ have distinct first components, and there are at most $|U_1|$ of them, and none if $L_2=\emptyset$. In the same way there are at most $|U_2|$ members with $b\in U_2$. If $L_2=\emptyset$, the bound for $A_2$ with weight $W\mu_1$ gives $\mathrm{wt}_W(C)\le|U_2|\le W\mu_1\mu_2+e_2$. Otherwise we use the bound for $A_1$ with weight $W|L_2|$ and then the bound for $A_2$ with weight $W\mu_1$:
\[\mathrm{wt}_W(C)\le W|L_2|\,|L_1|+|U_1|+|U_2|\le W\mu_1|L_2|+|U_2|+e_1\le W\mu_1\mu_2+e_1+e_2.\qedhere\]
\end{proof}

Put $e_i=0$ for even $t_i$ and $e_i=n$ for odd $t_i$. Then $M_n(R_i)$ has the bound $(\mu_i,e_i)$: a compatible set together with $0$ is admissible, and for $n=3,4$ the inequality $\mathrm{wt}_W\le W\mu_i+e_i$ for admissible sets was proved above. For $n=2$ it is the weighted bound for $M_2$ over a chain ring used in~\cite{m2} (\path{ZdgChain.wt_le_bnd}). A clique of $\Gamma(M_n(R))$ together with $0$ is compatible, so Lemma~\ref{prodlem} with $W=1$ gives the upper bound $\prod_i\mu_i+nh-1$. This part does not use the assumption that $n=2$ or $h\le1$.

For the lower bound, each $M_n(R_i)$ contains a compatible set $K_i\cup E_i$, where $K_i$ consists of $\mu_i$ matrices of square zero, among them $0$, and $E_i$ of $e_i$ matrices with nonzero square. For even $t_i$, take for $K_i$ all matrices with entries in $\pi_i^{t_i/2}R_i$, and $E_i=\emptyset$. Let $t_i=2l+1$. For $n=2$ take for $K_i$ the matrices whose $(1,2)$ entry lies in $\pi_i^lR_i$ and whose other entries lie in $\pi_i^{l+1}R_i$, and $E_i=\{\pi_i^le_{11},\pi_i^le_{22}\}$. For $n=3,4$ take the cliques of Sections~2 and~5 together with $0$: $K_i$ is their square-zero part and $E_i$ consists of the remaining $n$ members. In all cases $K_iK_i=0$ if $t_i$ is even or $n=2$. Now let
\[C=(K_1\times\dots\times K_k)\cup\{\varepsilon_i(u):1\le i\le k,\ u\in E_i\},\]
where $\varepsilon_i(u)$ has $i$-th component $u$ and all other components $0$. Then $C$ is compatible. Indeed, for two members of $K_1\times\dots\times K_k$ the components annihilate on both sides except possibly in one index $j$, in which they are either equal, with square zero, or annihilate on one side. For $\varepsilon_i(u)$ and $x\in K_1\times\dots\times K_k$ only the index $i$ matters, and $u$, $x_i$ are compatible. Finally $\varepsilon_i(u)\varepsilon_j(v)=0$ for $i\ne j$, and for $i=j$ one uses that $E_i$ is compatible. The nonzero members of $C$ are zero divisors, and $|C|=\prod_i\mu_i+nh$, so $C\setminus\{0\}$ is a clique of the required size. This proves Theorem~\ref{pir}.\qed

Corollary~\ref{zm} follows with $\Z/m\Z\cong\prod_{p\mid m}\Z/p^{a_p}\Z$: here $\mu_p=p^{2a_p}$ for even $a_p$ and $p^{2a_p-1}$ for odd $a_p$, so $\prod_p\mu_p=m^2/s$. For $n=3,4$ and $h\ge2$ we do not know the value of $\omega(\Gamma(M_n(R)))$.

\section{Formal verification}
\sloppy
Theorems~\ref{main}, \ref{four} and~\ref{pir}, Corollary~\ref{zm} and Lemma~\ref{sq} are verified in Lean~4 (v4.36.0) with Mathlib v4.36.0, in the repository
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
commit \texttt{36b13c48d89f15fd991084c9dd0e9e8db55c2d6e}
\end{center}
in the files \path{Proofs/ZdgM3Chain.lean}, \path{Proofs/ZdgM4Chain.lean} and \path{Proofs/ZdgPIR.lean}. The hypotheses on $R$ are the structure \texttt{ZdgChain.Chain} (the non-units are the multiples of $\pi$, $\pi^t=0\ne\pi^{t-1}$, $|R|=q^t$); Theorem~\ref{main} is \path{ZdgM3Chain.cliqueNum_matrix} and the case $R=\Z/p^t\Z$ is \path{ZdgM3Chain.cliqueNum_zmod}. Theorem~\ref{four} is \path{ZdgM4Chain.cliqueNum_matrix} (with \path{ZdgM4Chain.cliqueNum_zmod}), and Lemma~\ref{sq} is contained in \path{ZdgM4Chain.field_base}. Theorem~\ref{pir} is \path{ZdgPIR.cliqueNum_matrix_pir}, where the decomposition of $R$ is a hypothesis given as a ring isomorphism, and Corollary~\ref{zm} is \path{ZdgPIR.cliqueNum_two_zmod'}. The commands \texttt{lake build} \path{Proofs.Check.ZdgM3Chain}, \texttt{lake build} \path{Proofs.Check.ZdgM4Chain} and \texttt{lake build} \path{Proofs.Check.ZdgPIR} print the axioms: only \path{propext}, \path{Classical.choice} and \path{Quot.sound}.

\section*{Acknowledgments}
This note and its Lean~4 formalization were produced primarily by AI (Claude and other models) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}